\documentclass[11pt]{article}
\usepackage[a4paper,margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{example}[theorem]{Example}
\newcommand{\R}{\mathbb R}
\newcommand{\norm}[1]{\left\|#1\right\|}
\newcommand{\cC}{\mathcal C}
\newcommand{\eps}{\varepsilon}
\title{Sharp coercivity and failure of algebraic stability\break for separately observed vector residuals}
\author{Lin Tao\\\small Independent Researcher, Shanghai, China\\\small\texttt{lintao\_mailbox@163.com}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We study a scalar target in two separately observed algebraic and differential vector residuals, with a compact family of coefficients and no derivative bound on the algebraic observation error. Exclusion of a nonzero local longitudinal profile gives exact zero-record rigidity. At coefficient zeros, either a transverse first derivative or an enclosure by two nonzero sites suffices to give the sharp interior modulus $\delta^{m/(m+1)}$ under a $C^m$ target cap; away from zeros the modulus is linear. An explicit compact near-alignment family has exact rigidity and uniform convergence but fails every positive algebraic modulus. A separate exact example distinguishes zero-record control from arbitrary-record recovery when coefficients are unknown. For fixed known coefficients the stated rates are sharp deterministic minimax rates.
\end{abstract}
\section{Observation contract and main result}
Let $I=[a,b]$ be a nondegenerate bounded interval, let $J\subset(a,b)$ be a nonempty compact set, and fix integers $k\ge2$, $m\ge1$ and $M>0$. Let $\cC$ be a nonempty compact subset of
\[
 C^0(I;\R^k)\times C^1(I;\R^k)
\]
in the indicated uniform norms. Every $(A,D)\in\cC$ has $A(s)\ne0$ for all $s\in I$. We use the Euclidean vector norm and the ordinary $C^m$ cap on a real scalar $T$; for definiteness, take the sum of the uniform derivative norms. A vector $Z$ belongs to $C^1(I;\R^k)$ without a separate cap. The two measured residuals are
\begin{equation}\label{eq:obs}
 R_0=Z-DT,\qquad R_1=Z'-(A+D')T.
\end{equation}
Each is measured with independent deterministic uniform error tolerance $\delta$. For a zero reported record define its target radius
\[
 \mathcal R_J(\delta)=\sup\left\{\norm{T}_{C(J)}:
 (A,D)\in\cC,\ \norm{T}_{C^m(I)}\le M,\ 
 \norm{R_0}_\infty,\norm{R_1}_\infty\le\delta\right\}.
\]
The bounds on the two residuals are separate; $R_0'$ is not constrained. This is different from a prescribed singular scalar differential residual. For instance the Hyers--Ulam estimates of Anderson and Otto \cite[Lemma 2.3]{AO} concern proximity to exact solutions of a specified first-order singular equation. Here an unobserved auxiliary vector $Z$ and a separately bounded algebraic residual require a different argument.

We use the following no-profile condition:
\begin{equation}\tag{P}\label{eq:P}
 \begin{gathered}\text{No member has }D=L A\text{ on a nonempty open interior interval}\\ \text{with } L\text{ continuous and nowhere zero.}\end{gathered}
\end{equation}
At a target zero $s_0\in J$, $D(s_0)=0$, consider two alternative conditions:
\begin{equation}\tag{B}\label{eq:B}
 A(s_0),D'(s_0)\text{ are linearly independent},
\end{equation}
or
\begin{equation}\tag{E}\label{eq:E}
 \text{there are }a<s_-<s_0<s_+<b\text{ with } D(s_-)\ne0,\ D(s_+)\ne0.
\end{equation}
The enclosure sites in (E) may depend on the member and the zero. They need not be observable sites, predetermined sampling tags or separated by a uniform coefficient-dependent bound. A whole zero block may be between the sites. In the compactness argument it is the limiting coefficient that must satisfy the stated alternative.
\begin{theorem}\label{thm:main}
Under (P), $\mathcal R_J(0)=0$ and $\mathcal R_J(\delta)\to0$ as $\delta\downarrow0$, uniformly over the compact class. If at every target zero of every member either (B) or (E) holds, then
\[
 \mathcal R_J(\delta)=
 \begin{cases}
 \Theta(\delta),&\text{if no allowed }D\text{ has a zero on }J,\\
 \Theta(\delta^{m/(m+1)}),&\text{otherwise}.
 \end{cases}
\]
Constants depend on $\cC,I,J,m,M$. Each lower bound may use a single fixed allowed coefficient pair. For fixed known coefficients, the target-reconstruction minimax error from arbitrary noisy reports of \eqref{eq:obs} has the same order as the corresponding fixed-coefficient radius. No arbitrary-pair claim is made for unknown coefficients.
\end{theorem}

The two alternatives are sufficient rather than a characterization. The distinction is essential: Theorem~\ref{thm:failure} exhibits a compact class satisfying (P) on which no uniform positive power is possible. Example~\ref{ex:unknown} gives a different obstruction even without zeros.

\section{Exactness and local linear control}
\begin{lemma}\label{lem:exact}
Condition (P) implies exact zero-record uniqueness of $T$ even if $T$ is merely continuous. Uniform qualitative stability holds under the compact class and target cap above.
\end{lemma}
\begin{proof}
Suppose both residuals vanish. If $T$ is nonzero at an interior point, restrict to an open interval where $T\ne0$. Either $D$ vanishes identically there, so $Z=0$ and $Z'=AT\ne0$, a contradiction, or a component $D_j$ is nonzero on a smaller open interval. There $T=Z_j/D_j$ is $C^1$; differentiating the \emph{exact} relation gives $DT'=AT$. Consequently $T'$ is nowhere zero there and $D=A(T/T')$, contrary to (P). Continuity gives $T=0$ on $I$.

For a sequence of allowed worlds with $\delta_i\to0$, after subselection $(A_i,D_i)\to(A_*,D_*)\in\cC$ in $C^0\times C^1$ and $T_i\to T_*$ uniformly, using the bounded first derivative. Write $e_i=R_{0,i}$ and $f_i=R_{1,i}$, so
\begin{equation}\label{eq:res}
 Z_i=D_iT_i+e_i,\qquad Z_i'=(A_i+D_i')T_i+f_i,
 \qquad \norm{e_i}_\infty,\norm{f_i}_\infty\le\delta_i .
\end{equation}
The first identity gives $Z_i\to Z_*=D_*T_*$ uniformly; integrating the second shows that $Z_*$ is $C^1$ with $Z_*'=(A_*+D_*')T_*$. The exact argument yields $T_*=0$. Since every such sequence has a subsequence with that limit, the uniform norm of $T_i$ tends to zero.
\end{proof}

\begin{lemma}\label{lem:local}
Along a convergent coefficient sequence as in Lemma~\ref{lem:exact}, if $x_i\to x_*$ is interior and $D_*(x_*)\ne0$, then every admissible sequence satisfies $|T_i(x_i)|=O(\delta_i)$.
\end{lemma}
\begin{proof}
Otherwise take a subsequence with $\lambda_i=|T_i(x_i)|>0$ and $\delta_i/\lambda_i\to0$, with a fixed sign of $T_i(x_i)$. A component $D_{*,j}$ is nonzero in a fixed neighborhood of $x_*$. For $W_i=Z_{i,j}/\lambda_i$ the undifferentiated estimates \eqref{eq:res} imply
\[
 \frac{T_i}{\lambda_i}=\frac{W_i}{D_{i,j}}+O(\delta_i/\lambda_i),\qquad
 W_i'=\frac{A_{i,j}+D_{i,j}'}{D_{i,j}}W_i+O(\delta_i/\lambda_i).
\]
The coefficient converges uniformly, forcing vanishes uniformly, and $W_i(x_i)\to\pm D_{*,j}(x_*)\ne0$. The scalar linear integral equation, forward and backward, gives uniform convergence on a fixed smaller interval to a nonzero local solution. Thus $T_i/\lambda_i\to\tau$ uniformly there, with $\tau\ne0$ near $x_*$. For every component the first residual gives $Z_i/\lambda_i\to D_*\tau$; integrating the second gives
$$(D_*\tau)'=(A_*+D_*')\tau.$$
The nonzero component yields $\tau\in C^1$; hence $D_*\tau'=A_*\tau$, which contradicts (P) on a smaller interval as in Lemma~\ref{lem:exact}. No normalized target bound on that neighborhood was assumed.
\end{proof}

If there are no target zeros, a violating sequence of points in $J$ would have a subsequential limit with nonzero $D_*$; Lemma~\ref{lem:local} gives the desired uniform linear bound. The proof allows coefficient zeros elsewhere in $I$.

\section{A uniform two-scale estimate at target zeros}
To prove the power upper in Theorem~\ref{thm:main}, suppose it fails. Take $\delta_i\downarrow0$ and points $x_i^0\in J$ with
\[
 |T_i(x_i^0)|/\delta_i^{m/(m+1)}\longrightarrow\infty.
\]
Pass to a limiting coefficient and $x_i^0\to s_0\in J$. Lemmas~\ref{lem:exact} and \ref{lem:local} give $\norm{T_i}_\infty\to0$ and $D_*(s_0)=0$. Condition (B) or (E) holds there for the limiting pair. We select centers differently in these two cases.

\paragraph{Rank selection.}
If (B) holds at $s_0$, start at $x_i^0$, amplitude $\lambda=|T_i(x)|$. If there is a point within distance $\lambda^{1/m}$ with amplitude greater than $2\lambda$, move to it and repeat. Each step doubles the amplitude, so it terminates. The sum of the distances is at most $c_m\norm{T_i}_\infty^{1/m}$ by a geometric series. The construction stays strictly inside $I$ for large $i$ because this bound tends to zero and the initial points lie in $J$. The terminal center $x_i\to s_0$ has amplitude $\lambda_i\ge |T_i(x_i^0)|$, and
\[
 |T_i(x)|\le 2\lambda_i\qquad (|x-x_i|\le\lambda_i^{1/m}).
\]
There is no assertion of a true maximizer at the center.

\paragraph{Enclosure selection.}
If (E) holds, choose the two fixed nonzero sites for the limiting pair. Eventually the initial point lies between them, and both endpoint amplitudes are $O(\delta_i)$ by Lemma~\ref{lem:local}. Select a true maximum of $|T_i|$ on $[s_-,s_+]$ at $x_i$ and put $\lambda_i=|T_i(x_i)|$. It is interior for large $i$ since the initial violating amplitude dominates $\delta_i$. After subselection $x_i\to x_*\in[s_-,s_+]$. The limit cannot be an endpoint or a point with $D_*(x_*)\ne0$, by the same local lemma. Thus it has a fixed interior margin and $D_*(x_*)=0$. Moreover $|T_i|\le\lambda_i$ on the whole enclosure. No rank is required at $x_*$, which need not equal $s_0$.

In either case put
\[
 h_i=\lambda_i^{1/m},\quad d_i=D_i(x_i),\quad A_0=A_*(x_*),\quad b_0=D_*'(x_*),
\]
with $x_*=s_0$ in the rank case. We have $A_0\ne0$, $d_i\to0$, $h_i\to0$ and
\begin{equation}\label{eq:small}
 \delta_i/(\lambda_i h_i)\to0,\qquad \delta_i/\lambda_i\to0.
\end{equation}
The first limit follows from the violating amplitude inequality. Take a common sign subsequence for $T_i(x_i)$.

\subsection{Coefficient scale comparable to or smaller than the target scale}
If $\norm{d_i}/h_i$ stays bounded, take $d_i/h_i\to d_0$ and set
$\tau_i(u)=T_i(x_i+h_i u)/\lambda_i$ for $|u|\le1$. It is bounded by 2 (or 1 for enclosure), with uniform $m$th derivative bound $M$. These bounds give equicontinuity on $[-1/2,1/2]$: for $m=1$ the first derivative is bounded directly, and for $m>1$ Taylor's formula at $m$ distinct points of fixed small offsets in $[-1,1]$ bounds the lower derivative coefficients through the invertible Vandermonde matrix and bounded remainder. Thus $\tau_i\to\tau$ on a smaller interval after subselection; $|\tau(0)|=1$.

Compact convergence of the $C^1$ coefficients gives
\[
 \frac{D_i(x_i+h_i u)}{h_i}\longrightarrow d_0+ub_0,
 \qquad D_i'(x_i+h_i u)\longrightarrow b_0
\]
uniformly locally, by integrating the first derivative. The first residual normalized by $\lambda_i h_i$ gives convergence of the vector $Z_i(x_i+h_i u)/(\lambda_i h_i)$ to the product $P(u)=(d_0+ub_0)\tau(u)$. The scaled derivative equation, integrated, gives
\begin{equation}\label{eq:product}
 P\in C^1,\qquad P'(u)=(A_0+b_0)\tau(u).
\end{equation}
Both errors vanish by \eqref{eq:small}. This argument does not assume convergence of derivatives of $\tau_i$.

\subsection{Coefficient scale larger than the target scale}
Otherwise take a subsequence with $\sigma_i=\norm{d_i}\gg h_i$, $\sigma_i\to0$, and $d_i/\sigma_i\to d_0$ with $\norm{d_0}=1$. Now
\[
 D_i(x_i+\sigma_i u)/\sigma_i\to d_0+ub_0
\]
with the scaled derivative convergence as above. At this larger scale we cannot infer bounded derivatives or even a bound on $T_i/\lambda_i$ in the rank case. Choose a row $j$ with $d_{0,j}\ne0$ and a small fixed neighborhood of $0$ where the scaled component stays bounded away from zero. Let
\[
 W_i(u)=Z_{i,j}(x_i+\sigma_i u)/(\lambda_i\sigma_i).
\]
The two residuals give, at the actual scaled point,
\begin{align*}
 T_i/\lambda_i&=W_i/(D_{i,j}/\sigma_i)+O(\delta_i/(\lambda_i\sigma_i)),\\
 W_i'&=(A_{i,j}+D_{i,j}')T_i/\lambda_i+O(\delta_i/\lambda_i).
\end{align*}
The errors vanish by \eqref{eq:small} and $\sigma_i\gg h_i$. The scalar linear equation and the initial value $W_i(0)\to\pm d_{0,j}$ yield local uniform convergence; in particular $T_i/\lambda_i\to\tau$ with $|\tau(0)|=1$. Integrating the other vector components as before gives \eqref{eq:product}. This is transport of the normalized target via a genuine nonzero row, not differentiation of the noisy algebraic data.

\subsection{Contradictions in both selections}
In the rank selection, $A_0,b_0$ are independent. The continuous $\tau$ is nonzero near 0. The affine vector $d_0+ub_0$ is nonzero except possibly at one point; choose a smaller open interval where one of its components does not vanish. By \eqref{eq:product}, division by that component shows $\tau\in C^1$ there, and
\[
 (d_0+ub_0)\tau'=A_0\tau .
\]
Since $A_0\ne0$ and $\tau\ne0$, $\tau'$ is nonzero, so the affine vector is collinear with $A_0$ on the interval. Varying $u$ forces $b_0$ collinear with $A_0$, impossible.

In the enclosure selection, at both scales $|\tau(u)|\le1$ near 0 because the center was a true maximum on the fixed enclosure; $|\tau(0)|=1$. If $d_0\ne0$, division by a nonzero component makes $\tau$ differentiable at zero and the signed nonzero maximum implies $\tau'(0)=0$. Equation \eqref{eq:product} then yields $A_0\tau(0)=0$. If $d_0=0$ (possible only at the small scale), the difference quotient of $P(u)=ub_0\tau(u)$ at zero equals $b_0\tau(0)$ by continuity, again forcing $A_0\tau(0)=0$. Both contradict $A_0\ne0$. No differentiability of $\tau$ was used at a simultaneous zero. This exhausts all scales and proves the power upper.

\section{Matching lower bounds and minimax interpretation}
At any fixed allowed coefficient with $D(s_0)=0$ for $s_0\in J$, choose a smooth compactly supported real bump $\chi$ on $(-1,1)$ with $\chi(0)=1$. For small $h$ put
\[
 T_h(s)=c h^m\chi((s-s_0)/h),\qquad
 Z_h(s)=\int_a^s (A(t)+D'(t))T_h(t)\,dt ,
\]
with fixed $c>0$ small enough for the entire $C^m$ cap. Then $R_1=0$ exactly. The integral, including its constant tail outside the bump, is $O(h^{m+1})$. Since $D(s_0)=0$ and $D\in C^1$, $DT_h=O(h^{m+1})$ on the bump and vanishes off it. Thus $\norm{R_0}_\infty\le C h^{m+1}$, while $|T_h(s_0)|=c h^m$. Choosing $h=(\delta/C)^{1/(m+1)}$ gives a lower of the matching order for all sufficiently small $\delta$. With no target zero, take a fixed allowed coefficient, $T=c\delta$ constant, $Z=0$, and $c$ sufficiently small, obtaining the linear lower.

For fixed known coefficients, \eqref{eq:obs} is linear in $(T,Z)$. Any two legal worlds consistent with one report at tolerance $\delta$ have target difference with cap $2M$ and residual difference bounded by $2\delta$. The upper bound applies to this difference in the singleton coefficient class; selecting any feasible world gives a worst-case error bounded by that target diameter. Conversely, the constructed nonzero target and the null world have a common allowed zero report, so any reconstruction has worst-case error at least half their target separation. This proves the deterministic minimax statement of Theorem~\ref{thm:main}.

\section{Two distinct obstructions and a degenerate example}
\begin{theorem}\label{thm:failure}
Compactness and (P) alone allow exact zero-record uniqueness and uniform convergence, yet no bound $\mathcal R_J(\delta)=O(\delta^p)$ for any fixed $p>0$, even when the target is evaluated at a single fixed interior point.
\end{theorem}
\begin{proof}
Take $I=[0,1]$, $J=[1/4,3/4]$, $k=2$, $A=(1,0)$, and the compact class of constant vector coefficients
\[
 D_i=\eps_i(1,\eta_i),\quad \eps_i=i^{-1},\quad
 \eta_i=\exp(-1/\eps_i^2), \qquad D_*=0 .
\]
Each $D_i$ is not collinear with $A$; the zero limit has no nowhere-zero profile either. Thus (P) holds even at the limit and Lemma~\ref{lem:exact} applies. At $D_*$ condition (B) fails and no enclosure exists.

Fix $0<c\le M/(m+1)$. Choose
\[
 T_i(s)=c\eps_i^m\exp((s-1)/\eps_i),\qquad Z_i(s)=D_iT_i(s).
\]
All derivatives through order $m$ have norms at most $c\eps_i^{m-j}$ in order $j$, so the cap holds. Exactly $R_0=0$ and $R_1=(0,\eta_i T_i)$, hence the actual zero-report tolerance is $\delta_i=c\eps_i^m\exp(-1/\eps_i^2)$. At $s=1/2$,
\[
 \frac{|T_i(1/2)|}{\delta_i^p}
 =c^{1-p}\eps_i^{m(1-p)}
   \exp\left(p/\eps_i^2-1/(2\eps_i)\right)\longrightarrow\infty
\]
for every $p>0$. Each fixed nonzero coefficient separately has a linear bound; the constants are not uniform. This is a worst-case allowed coefficient at each tolerance, not a coefficient changing within one observation. Even if coefficients are known but a uniform guarantee over the class is required, the same lower pairs can use the single fixed $D_i$ at tolerance $\delta_i$.
\end{proof}

\begin{example}[Unknown coefficients]\label{ex:unknown}
On $I=[-1,1]$ choose $A=(1,0)$ and allow the two constant coefficients $D_1=(0,1)$, $D_2=(1,1)$. They satisfy (P), with no zeros. Put $T_1=c(1-s)$, $T_2=-cs$, $Z_j=D_jT_j$ for small fixed positive $c$. Both worlds have $R_0=0$ and exactly the same $R_1=(-c+cs,-c)$, although $T_1-T_2=c$. Thus even exact linear zero-fiber stability gives no arbitrary-record uniqueness if the two compared worlds are permitted different coefficients.
\end{example}

\begin{example}[Rank need not be imposed]
For $A=(1,0)$, $D=(0,s^2)$ on an interval containing zero in its interior, condition (B) fails at $0$, yet (E) holds. Alternatively the first coordinate satisfies $Z_1=O(\delta)$ and $Z_1'=T+O(\delta)$. For a fixed smooth compact kernel of integral one and moments through order $m-1$ zero, convolution at scale $h$ approximates $T$ on a compact interior target within $O(h^m)$ by Taylor expansion. Such a kernel exists by solving the moment Gram system against a positive compact bump. Integration by parts of the $Z_1'$ term bounds the convolution by $O(\delta/h+\delta)$. Taking $h=\delta^{1/(m+1)}$ gives the same power upper; the preceding bump lower applies at zero. In contrast a true nonzero profile $D=A$ constant admits exact nonzero $T=ce^s$, $Z=DT$. Neither the sufficient alternatives nor the failure family above is a complete classification.
\end{example}

\section{Scope}
The essential features are a compact coefficient prior including limiting degeneracies, separate residuals rather than a derivative of their difference, and a prior scalar derivative cap. The theorem is local in the sense of a fixed interior target and is uniform over the specified class. It makes no inference about an underlying field equation, a universal physical law or arbitrary coefficient identification. Any application to nonlinear observations requires deriving these two residual equations for the actual difference of physical worlds, including the legal coefficient family, rather than assuming such a reduction. The two exact symbolic diagnostic scripts supplement the proof and can be replayed from the accompanying source; they do not prove the uniform compactness argument.

\paragraph{Use of AI.} This work was developed under the author's direction with extensive assistance from OpenAI ChatGPT in mathematical research, proof checking, and manuscript preparation. Exact Python checks supplement the analytic arguments.


\begin{thebibliography}{9}
\bibitem{AO} D.~R. Anderson and J.~M. Otto, Hyers--Ulam stability of certain singular linear differential equations, arXiv:1307.3287v2 (2013).
\end{thebibliography}
\end{document}